\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage[top=27mm,bottom=27mm,left=27mm,right=27mm,headheight=14pt]{geometry}
\usepackage{fancyhdr}
\definecolor{ink}{HTML}{163D61}
\definecolor{sea}{HTML}{11685C}
\usepackage[colorlinks,allcolors=ink,hypertexnames=false]{hyperref}
\hypersetup{
  pdfauthor={YURI ODAGIRI},
  pdftitle={A relative subspace theorem and sharp multiplicative approximation with sparse perturbations},
  pdfsubject={Preprint in number theory}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\kk}{\overline{\Q}}
\newcommand{\PP}{\mathcal P}
\newcommand{\HT}{\mathrm H}
\newcommand{\out}{\mathrm{out}}
\newcommand{\PO}{P_{\out}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\Fr}{\operatorname{Frac}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\linkup}[2]{\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/NumberTheory/Transcendence/#1}{#2}}
\begin{document}
\begin{center}
{\small\sffamily\bfseries\color{sea} NUMBER THEORY}\\[10pt]
{\LARGE\bfseries\color{ink}A relative subspace theorem and sharp\\[3pt] multiplicative approximation\\[3pt] with sparse perturbations\par}
\medskip
{\large \href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}\\[5pt]
{\small\sffamily Preprint \enspace $\cdot$ \enspace 31 December 2026}
\end{center}

\begin{abstract}
We study products of errors in fixed systems of linear forms over
a compositum $F=\Omega E$. The field $\Omega$ satisfies a projective
subspace theorem, and $E$ admits approximations by rational expressions
in numbers of small height and $S$-units. We prove that $\Omega$ and
$E$ are linearly disjoint over $\kk$. For forms over $F$, one real
limiting subspace satisfies
both a weight inequality and a strict rank bound. Under a determinant
test on real subspaces, a fixed $n$ by $m$ matrix $X$ over $F\cap\R$
then satisfies
\[
 \PO(q)\PO(h)\PO(p)\prod_i |(Xq+Yh+b-p)_i|\ge H^{n-\epsilon}
\]
for all integer $q$ of sufficiently large height $H=\|q\|_\infty$,
all integer $h$ with $|h_j|\le H^{1-\tau}$ and all integer $p$.
Here $Y,b$ over $F\cap\R$, $\epsilon>0$ and $0<\tau\le1$ are fixed.
The product $\PO$ uses the parts of the coordinates away from a fixed
finite set of primes, counting zero as one. If $[X\mid Y]$ passes the
same test, then for $b=0$ and each $0<\tau<1$ a single sequence shows
that the exponent $n$ and the powers of all integer coordinate factors
are sharp. Every real $x\in F\setminus E$
has polynomial approximation exponents $w_d(x)=d$ for all $d\ge1$.
For the field of curve periods this includes the sum of $\pi$ and
Liouville's constant.
\end{abstract}
\section{The example and the problem}
\label{sec:example}
Let $S_0$ be a finite set of rational primes. For $a\in\Z\setminus\{0\}$ put
$a_{\out}=|a|\prod_{p\in S_0}|a|_p$, with $|p|_p=p^{-1}$, and put
$0_{\out}=1$. For an integer vector $a$ write $\PO(a)=\prod_j(a_j)_{\out}$.
Consider
\[
 \Lambda=\sum_{j\ge1}10^{-j!},\qquad x=\pi+\Lambda,\qquad
 X=\begin{pmatrix}-x^2&-2x^3\\2x&3x^2\end{pmatrix}.
\]
For every $\epsilon>0$ and all integers $u,v$ of sufficiently
large height $H=\max(|u|,|v|)$, we prove
\begin{equation}\label{eq:explicit}
 \begin{aligned}
 u_{\out}v_{\out}(p_1)_{\out}(p_2)_{\out}
 &\,|x^2u+2x^3v-p_1|\\
 &{}\cdot|2xu+3x^2v-p_2|\ \ge H^{2-\epsilon}
 \end{aligned}
\end{equation}
for \emph{all} integers $p_1,p_2$. We have negated the first row and
replaced its numerator by its negative. Both absolute values and the
parts away from $S_0$ are unchanged by this sign change.
The relation $3X_{11}+X_{22}=0$ between the two diagonal
entries (numbered from one here) precludes an argument requiring
linear independence of all the minors together with $1$.

The same number $x$ has the exact polynomial approximation exponents
\[
 w_d\left(\pi+\sum_{j\ge1}10^{-j!}\right)=d
 \qquad (d\ge1).
\]
Here $w_d$ measures small nonzero values of integer polynomials
of degree at most $d$ in terms of their coefficient height.
Corollary~\ref{cor:power} proves this for a whole class of real numbers.

The numerator matters even in one dimension. A bound in terms
of the distance to the nearest integer cannot distinguish two
numerators with very different parts away from $S_0$. We retain
both parts in \eqref{eq:explicit} and allow every choice of $p$.
Theorem~\ref{thm:R} also allows an inhomogeneous term $Yh+b$.
The entries of $Y$ and $b$ are fixed real elements of the compositum
in Section~\ref{sec:setup}. The coordinates of $h$ are bounded by
$H^{1-\tau}$ for a fixed $0<\tau\le1$, and the product acquires the
additional factor $\PO(h)$. For suitable matrices and each
$0<\tau<1$, a single sequence realizes the optimal powers of all
the integer coordinates, including those of $h$
(Corollary~\ref{cor:simultaneous}).

\paragraph{The determinant condition.}
Write $k=\overline{\mathbb Q}\subset\C$. The perturbations form a
field $E$ containing $k$, defined by simultaneous approximations in
Definition~\ref{def:E}. For an $n$ by $m$ matrix $X$ our test requires
$\det(XA-B)\ne0$ for every $(m+n)$ by $n$ matrix $\binom AB$ of
rank $n$ whose entries are real and algebraic over $E$.
Testing complex entries algebraic over $E$ would exclude
$\bigl(\begin{smallmatrix}x&-x^2\\x^2&x\end{smallmatrix}\bigr)$
at the same $x=\pi+\Lambda$. The real test succeeds there
(Example~\ref{ex:realplane}).

After transposition and a change of sign in $B$, these determinants
have the same form as the defining polynomials of the hypersurfaces in \cite[(2.3)--(2.5)]{BKM}. In
that setting the test concerns the image of the support in each
ball and uses real coefficient matrices. Let $\mu$ be a Federer
measure on an open subset of Euclidean space, and let $\Phi$ be a
continuous matrix-valued map on that set. If the pair $(\Phi,\mu)$ is
good and weakly non-planar, the image measure is strongly extremal
\cite[Theorem~2.3]{BKM}. Here the matrix is specified in
advance. The coefficients of the numerical test come from a fixed
subfield of $\R$. Its formal counterpart in Section~\ref{sec:R}
allows arbitrary real test matrices by separating the two fields.

\paragraph{Weights and the coefficient fields.}
Breuillard and de Saxc\'e obtain a filtration by rational subspaces
and asymptotic slopes of successive minima for almost every matrix
on an analytic manifold under an algebraicity hypothesis on the
Zariski closure \cite[Theorem~3]{BdS}. Their $S$-arithmetic inheritance
principle concerns a good measure and the Pl\"ucker closure of its
support \cite[Theorem~9]{BdS}. Twisted heights over number fields
also encode weights on linear forms, as in
\cite[Theorem~2.3]{EF}. In the moving-target theorem recorded in
\cite[Theorem~2.8]{GW}, the hyperplanes are defined over a number
field and have height negligible relative to the points. The unit
variables below may have height of the same order as our scale.
A difficulty for our fixed matrices is that
both coefficient fields may contain transcendental numbers. We
separate the two factors of a tensor product and work with the
formal rank of the restricted forms. The same limiting plane works
for all the tests in Theorem~\ref{thm:W}. Its strict rank constraint
is used to remove the smaller parameters from the test space.

For the field $\PP$ of curve periods, Krisman
\cite[Theorem~1.1]{Krisman} deduces transcendence of a lacunary
base expansion over $\PP$ from a subspace theorem. In particular
that result already covers transcendence of $\Lambda$ over $\PP$.
Darling \cite[Theorems~1--2]{Darling} uses a scalar two-coordinate
finite-prime estimate to control repeated digit blocks. The example
\eqref{eq:explicit} instead requires a product estimate at a
specified matrix involving both fields. In \cite[Theorem~1]{Low}, $\PP$ is shown to be linearly disjoint
over $\Q$ from the field generated over $\Q$ by real numbers with
linear block complexity in some integer base.
Long \cite[Theorem~1]{Long}
proves linear disjointness for broad Siegel $E$-values and Mahler
values using a subspace theorem for sets of positive upper density
\cite[Proposition~4]{Long}. He also proves a linear upper bound for
polynomial approximation exponents of transcendental numbers in
the algebraic closure of their compositum \cite[Theorem~1]{LongClass}.
Our letter $E$ refers to an approximation condition, independent of
any functional equation. We obtain the exact polynomial exponents
for real elements of $\Omega E$ outside $E$ in
Corollary~\ref{cor:power}.

\paragraph{Plan of the proof.}
Sections~\ref{sec:plane} and~\ref{sec:pivot} construct the plane and
select the columns used in the subspace theorem. There are two
applications of this selection. A scalar estimate first separates the
fields in Section~\ref{sec:sep}. For a system of forms the same
selection gives the weight inequality in Section~\ref{sec:W}.
A second use of the scalar estimate, now on a determinant, forces a
strict rank drop on that very plane. Section~\ref{sec:R} converts
these conclusions to a product bound by restricting to the coordinates
of full growth. To pass from a formal obstruction on a real plane
to a numerical one we approximate the coordinates by real elements
algebraic over $E\cap\R$, preserving each polynomial relation over
this field on a tail.
Section~\ref{sec:sharp} gives examples and constructs the sequences
proving sharpness. Section~\ref{sec:boundary} gives an independent proof
of the homogeneous nearest-integer bound. It uses the weight inequality
\eqref{eq:W} and the determinant condition \eqref{eq:r0} alone, without
the strict rank bound \eqref{eq:Wp}.

\section{Two fields and a matrix inequality}
\label{sec:setup}
Write $k=\kk\subset\C$. A number field $K$ has absolute values extending
the standard ones, with weights $d_v=[K_v:\Q_v]/[K:\Q]$. Use the absolute
logarithmic height $h$, so that $h([x])=\sum_vd_v\log\max_j|x_j|_v$
for $x\ne0$, and $h(u)=h([1:u])$.

\paragraph{External input $\mathrm{ST}(\Omega)$.}
For a field $k\subseteq\Omega\subseteq\C$ assume the following
statement for every number field $K$, every finite set $S$ of places
containing the infinite ones, and every dimension $\ell\ge2$.
At each infinite place $v$ choose a representing embedding
$\iota_v:K\to\C$ and a fixed system of $\ell$ independent linear forms
over $\Omega$. The system may depend on $v$. Apply $\iota_v$ to
the coordinates, leaving the coefficients fixed. At the finite places of
$S$ take the coordinate forms. For every $\epsilon>0$ the nonzero $x\in K^\ell$
satisfying
\[
 \prod_{v\in S}\prod_{i=1}^{\ell}
 \left(\frac{|M_{vi}(x)|_v}{\|x\|_v}\right)^{d_v}
 <\exp\bigl(-(\ell+\epsilon)h([x])\bigr)
\]
are covered by finitely many proper $K$-linear subspaces. Here
$\|x\|_v=\max_j|x_j|_v$.

Let $\PP$ be the field generated over $k$ by iterated integrals of
regular algebraic one-forms defined over $k$ on smooth affine
curves over $k$. The forms are finite sums $\sum f\,dg$ with $f,g$
in the coordinate ring over $k$. The paths are piecewise $C^1$ with
algebraic endpoints. The projective theorem in \cite{CP} gives
$\mathrm{ST}(\PP)$. It permits algebraic coefficients at finite
places, where we use the identity matrix. Its complex coefficient field
is precisely this embedded $\PP$ viewed over $\Q$.
For the rest of the paper assume $\mathrm{ST}(\Omega)$.

\begin{lemma}\label{lem:st}
For $N\to\infty$ let $x$ be nonzero and integral outside $S$,
with $h([x])\le CN$ and $C\ge0$. If the product of the unnormalised evaluations
with weights $d_v$ is at most $e^{-\kappa N}$ for some $\kappa>0$,
one fixed nontrivial $K$-linear relation holds infinitely often.
For $\ell=1$ such an estimate is impossible.
\end{lemma}
\begin{proof}
The sum over $S$ of $d_v\log\|x\|_v$ is at least $h([x])$.
Take $\epsilon=\kappa/(1+C)$. The strict inequality follows even
for height zero. Now use the finite cover. In dimension one the
product formula gives a fixed positive lower bound.
\end{proof}

\begin{definition}\label{def:E}
A finite tuple $u$ admits our approximations if one can first fix
a Galois number field $K\subset\C$, $S$, the number $s$ of variables $y$,
a degree bound $D$ and a constant $C>0$. For each $0<\sigma\le1$ and
$A\ge1$ one may then fix $t,U$ and a finite list of polynomial tuples
$(D_0,G_1,\ldots,G_g)$ over $K$ of total degrees at most $D$ in $y$
and $U$ in $z$, separately. At every sufficiently large integer $N$
one can choose one tuple and $y\in K^s,z\in K^t$ such that
\begin{equation}\label{eq:approx}
 h(y_i)\le C\sigma N,\qquad D_0(y,z)\ne0,\qquad
 |G_i(y,z)/D_0(y,z)-u_i|\le e^{-AN}.
\end{equation}
In particular, the number and degree bound of the $y$ variables stay
fixed as $\sigma$ decreases or $A$ increases. For each $j$ the
chosen sequence $z_j$ consists eventually of $S$-units
of height $O_{\sigma,A}(N)$ or has height $o(N)$. The latter alternative
allows zero. All these bounds refer to the same choices for every
sufficiently large $N$. The approximation uses the
distinguished inclusion $K\subset\C$. Denote the set of admissible
single entries by $E$.
\end{definition}
For bookkeeping we may invert one positive rational integer $m$.
Take the product of the distinct residue primes of the finite places
in $S$. For any $S$-unit $z$, some power $m^a$ clears the denominators
of both $z$ and $z^{-1}$. Indeed, each denominator is supported on these
primes, so their product divides a power of $m$. Conversely, for any
fixed $m$ these two integrality conditions imply $|z|_v=1$ wherever
$v$ is finite and $|m|_v=1$. These integrality conditions persist under
conjugation and passage to a compositum. We may enlarge $S$ to include
every place above a prime dividing $m$ and every place above $S_0$.

Two tuples can be approximated together over the compositum of their
Galois fields. Multiply the two integers $m$, concatenate the variable
blocks, and pair the two finite lists. If the denominators are $D_1,D_2$,
multiply the first numerators by $D_2$ and the second by $D_1$.
The degrees add and the ratios stay unchanged. Iteration gives one
approximation to any finite family of entries of $E$.

Algebraic constants have exact approximations over splitting fields.
For sums, products and reciprocals first request accuracy $A+1$.
Writing $\delta=e^{-(A+1)N}$, errors at most $\delta\le1$ in $u,v$
give errors at most $2\delta$ in their sum and
$(|u|+1+|v|)\delta$ in their product. If $u\ne0$, the approximants
eventually have modulus at least $|u|/2$, so interchanging numerator and
denominator costs at most $2\delta/|u|^2$ in the reciprocal.
Each bound is eventually at most $e^{-AN}$. Thus $E$ is a field containing $k$.

Append the Galois conjugates of the variables. The height is unchanged
and the new first block still has fixed size before $\sigma,A$ are chosen.
At any infinite place the representing embedding restricts to an
automorphism of $K$ followed by the distinguished inclusion.
Apply its inverse to the polynomial coefficients and use the corresponding
conjugate variables. The degrees stay unchanged and the embedding recovers
the original ratios.

Write $F=\Omega E$ and let $\bar E$ be the algebraic closure of $E$ in $\C$.
For $X\in M_{n,m}(F\cap\R)$ with $n,m\ge1$ put $D_X=[X\mid-I_n]$.
Write $K_0=\bar E\cap\R$. Our numerical test is
\begin{equation}\tag{R0$_{\R}$}\label{eq:r0real}
 \det(D_X C)\ne0\quad
 (C\in M_{m+n,n}(K_0),\ \rk C=n).
\end{equation}
We also use the stronger complex test
\begin{equation}\tag{R0}\label{eq:r0}
 \det(D_X C)\ne0\quad
 (C\in M_{m+n,n}(\bar E),\ \rk C=n).
\end{equation}
\begin{theorem}[Multiplicative approximation, R++]\label{thm:R}
Assume $\mathrm{ST}(\Omega)$ and \eqref{eq:r0real}. Fix $S_0$, $b\in(F\cap\R)^n$,
$Y\in M_{n,k_0}(F\cap\R)$, $k_0\ge0$, $0<\tau\le1$ and $\epsilon>0$.
For every $q\in\Z^m$ of sufficiently large height $H=\|q\|_\infty$,
every $h\in\Z^{k_0}$ with $|h_j|\le H^{1-\tau}$ and every $p\in\Z^n$,
\begin{equation}\label{eq:rpp}
 \PO(q)\PO(h)\PO(p)\prod_{i=1}^n |(Xq+Yh+b-p)_i|
 \ \ge H^{n-\epsilon}.
\end{equation}
\end{theorem}
When $k_0=0$ this is R+. Taking nearest integers then gives
$\PO(q)\prod_i\|(Xq+b)_i\|_{\R/\Z}\ge H^{-\epsilon}$ by starting
with $\epsilon/2$ and using $\PO(p)\ll H^n$. We call the homogeneous
case of this last assertion R. The height threshold may depend on $X,Y,b,S_0,\tau,\epsilon$
but is uniform in the three integer vectors. We make no effectivity
claim. Example~\ref{ex:realplane} separates the two tests.
We do not claim that either is necessary for \eqref{eq:rpp}.

\section{A filtration and a limiting plane}
\label{sec:plane}
The following construction uses $K$-valued sequences. Starting with finite
lists of sequences $a,y,z$, enumerate all polynomials over $K$ in these
lists. Successively choose infinite subsets on which the next polynomial
is identically zero or everywhere nonzero, and take a diagonal subsequence.
Modulo eventual equality, the generated ring is then a domain $\mathcal D$.
Each nonzero element is eventually nonzero, also on every further
subsequence. Write $M=\Fr(\mathcal D)$. Each of its elements admits
evaluation on a tail. We require a common tail only for finitely many
expressions at a time. Independence of finitely many elements over $K$
survives extension of the coefficients to $k$ after embedding. Indeed
expand the finitely many coefficients in a basis over the embedded $K$.

Let $A(L,P)$ be the $K$-span of the evaluated monomials
$y^\alpha z^\xi$ of total degrees $|\alpha|\le L,|\xi|\le P$.
Let $d(L,P)$ denote its dimension.
\begin{lemma}\label{lem:growth}
For nonnegative integral increments $b,c$,
\[
 \frac{d(L+b,P+c)}{d(L,P)}
 \le\frac{\binom{L+b+s}s}{\binom{L+s}s}
     \frac{\binom{P+c+t}t}{\binom{P+t}t}.
\]
\end{lemma}
\begin{proof}
Fix $P$. At level $L$, adjoin a slack coordinate
$\alpha_0=L-\sum_{i=1}^s\alpha_i$. Order the monomials
lexicographically by exponent vectors with a fixed coordinate order
and keep those outside the span of their predecessors. The kept
monomials give a basis. Decreasing any positive $y$ coordinate of a
kept monomial at level $L+1$ gives a kept monomial at level $L$,
also for the slack coordinate. Indeed, multiply a dependence on
earlier monomials at the lower level by the corresponding variable
(or by $1$ for slack). This preserves the order and contradicts the
choice at the higher level.

Assign weight $\alpha_i$ to the decrease of coordinate $i$. Each upper
monomial contributes $L+1$. A lower monomial with exponents $\beta$
receives at most $\sum_{i=0}^s(\beta_i+1)=L+s+1$. Hence
\[
 (L+1)d(L+1,P)\le (L+s+1)d(L,P).
\]
Iterate $b$ times, then interchange the two groups and iterate $c$
times. The products telescope to the displayed ratios, including
the case of an empty group.
\end{proof}

Suppose $a$ is a nonzero integer vector sequence of length $d$.
Fix positive degree increments $D,U$ and $\delta>0$. Start with
$l_0=p_0=0$. For $i=0,\ldots,d-1$ choose $L_i\ge l_i,P_i\ge p_i$,
and put $l_{i+1}=L_i+D,p_{i+1}=P_i+U$ so that
\begin{equation}\label{eq:stages}
 d(l_{i+1}+d l_i,p_{i+1}+d p_i)
 \le (1+\delta)d(L_i,P_i).
\end{equation}
Bound each binomial ratio separately by $\sqrt{1+\delta}$. In particular
all $l_i,L_i$ can be fixed using $s,D,d,\delta$ alone, before determining
$t,U$ or the sequences. The letters $p_i$ in this construction are degree bounds.

Define $A_i=A(l_i,p_i)$ and
\[
 \mathcal R_i=\{w\in A_i^{1\times d}:wa=0\},\qquad
 U_i=\Span_M\mathcal R_i,\qquad T_i=\ker_M U_i .
\]
The descending chain of $T_i$ contains $a\ne0$. Some consecutive
$T_i,T_{i+1}$ coincide, with common dimension $r\ge1$. Their annihilators
also coincide. The relation spaces over $K$ can still grow. Choose
$d-r$ rows in $\mathcal R_i$ forming an $M$-basis of $U_i$, and call
the resulting matrix $W_0$. A nonvanishing maximal minor and the
representations of a finite $K$-basis of $\mathcal R_{i+1}$ show that
the two evaluated kernels coincide on a tail. Call this plane $T_\nu$.
It is Galois invariant by construction, since $a$ is rational and all
conjugate variables were included. A chart with specified identity
rows has a unique basis matrix, hence is rational.

More explicitly, in the evaluated $W_0$ choose $d-r$ columns
with a minor of largest absolute value. Pass to a subsequence on
which this choice is fixed and call the complementary set $B_0$.
The minor is nonzero also over $M$. The kernel basis $C_M$ with
identity rows on $B_0$ evaluates to $C_\nu$ on a tail. By Cramer's rule,
the other entries are ratios of replacement minors to the chosen one
up to sign, hence have absolute value at most one. This description
includes $r=d$ with the empty minor equal to one. Extract
$C_\nu\to C_*$ with $(C_*)_{B_0}=I_r$ and put
$T=\operatorname{im}_{\R}C_*$. In Section~\ref{sec:W} the height is
$H=\|a_\nu\|_\infty$. If $a_\nu/H\to a_*$, then
$a_*\in T$ since $a_\nu=C_\nu(a_\nu)_{B_0}$. An identically zero
coordinate gives a constant relation already at the first stage,
so that coordinate vanishes on $T$.

Put $A^-=A(L_i,P_i)$, $A^+=A_{i+1}$ and $d_\pm=\dim_K A^\pm$.
\begin{lemma}\label{lem:bounds}
For $V=\sum_j a_j A^+$ and $\ell=\dim_K V$,
\begin{equation}\label{eq:bounds}
 r d_-\le r d_+\le\ell\le(1+\delta)r d_- .
\end{equation}
For any coordinate basis $B$ on $T$ the $r$ blocks $a_j A^+$ for
$j\in B$ give an injective map from $\bigoplus_{j\in B} A^+$.
\end{lemma}
\begin{proof}
For the upper bound use the fixed chart with
$\Delta=\det W_{0,B_0^c}\ne0$. Clearing this minor in the
lower-degree equations gives
\[
 \Delta V\subseteq\sum_{j\in B_0} a_j
 A(l_{i+1}+(d-r)l_i,p_{i+1}+(d-r)p_i).
\]
Multiplication by $\Delta$ is injective. Since $d-r\le d$,
\eqref{eq:stages} gives the upper bound. For $r=d$ the empty minor is one.

Now take any coordinate basis $B$ on $T$. Since $(C_*)_B$ is invertible,
the corresponding minor of $C_\nu$ is nonzero on a tail. Hence $(C_M)_B$
is invertible over $M$. Any relation $wa=0$ with entries in $A^+$
supported on $B$ lies in $\mathcal R_{i+1}$ and annihilates $C_M$,
so $w=0$. This proves injectivity and $r d_+\le\ell$.
The remaining inequality follows from $A^-\subseteq A^+$.
\end{proof}
We used $\Delta$ only to count dimensions. For any such $B$, choose
a monomial basis of $A^+$, take all the $B$ blocks and complete
to a basis of $V$ with generators
$x_c=a_{j_c}u_c$ where $u_c$ is a monomial. The map
\begin{equation}\label{eq:lift}
 V\longrightarrow M^{1\times r},\qquad
 \sum_j a_j u_j\longmapsto\sum_j u_j(C_M)_{j,*}
\end{equation}
is well defined on every presentation since its difference belongs to
$\mathcal R_{i+1}$. It is injective by $a=C_M a_{B_0}$. We use the
map to test rank. The input points for the subspace theorem retain the
coordinates $x_c$ up to a common integer. Since the normalized charts
are rational, the same expansion of the forms in this basis will give
both their numerical evaluations and the tensor identity \eqref{eq:tensor}.
\section{Retaining the leading coefficients}
\label{sec:pivot}
For any field $L/k$ the ring $\Omega\otimes_k L$ is a domain.
Suppose two nonzero tensors have product zero. Their finitely many right
coefficients generate a $k$-subalgebra $A$ of $L$. The product already
vanishes over $A$ since tensoring an inclusion over a field preserves
injectivity. In a $k$-basis on the left, choose one nonzero coefficient
from each tensor. Their product survives in some residue field of $A$
at a maximal ideal, since $A$ is a finitely generated domain over $k$
and the intersection of its maximal ideals is zero. The residue field
is $k$ by the weak Nullstellensatz \cite{Stacks}. Applying this specialization on the
right leaves both tensors nonzero in $\Omega$, a contradiction.

Put $\mathcal B=\Omega\otimes_k\C$ and $\mathcal L=\Fr(\mathcal B)$.
Limits in $\mathcal B$ below are taken inside $P\otimes_k\C$ for a
fixed finite-dimensional left $k$-space $P\subset\Omega$, by components
in a basis of $P$. Products are continuous in this sense after adjoining
the finitely many products of the chosen left basis elements.
If $\omega\in\Omega\setminus k$, evaluation kills
$\omega\otimes 1-1\otimes\omega$. This tensor is nonzero, as one sees
by applying on the right a $k$-linear functional vanishing on $1$
and nonzero on $\omega$.

At the infinite place $v$, write $u_c^v=\iota_v(u_c(\nu))$ and
$x_c^v=a_{\nu,j_c}u_c^v$. Work with the image of $A^-$ under
$\iota_v$ and extend its coefficients to $k$. Choose a basis in groups $\mathcal W_h$ and positive
scales $s_h$ with $s_{h+1}=o(s_h)$, so that within group $h$ the limits
$\ell_w=\lim w(\nu)/s_h$ are independent over $k$. Indeed, divide an
initial basis by the pointwise maximum of its absolute values and extract a
convergent subsequence. Choose a basis of a complement to the kernel of the
nonzero limit map over $k$. Recurse in the kernel. Its next maximum
is $o(s_1)$ and is eventually positive whenever the kernel is nonzero.
The dimensions decrease at each stage.

\begin{lemma}[Column selection]\label{lem:pivot}
Take an $r$ by $d$ matrix $P_\nu$ with entries given by fixed sums
$\sum_\alpha c_\alpha f_\alpha^v(\nu)$ where $c_\alpha\in\Omega$ and
$f_\alpha\in A(D,U)$. Use boldface for the tensor matrix
$\mathbf P_\nu$, with corresponding entries
$\sum_\alpha c_\alpha\otimes f_\alpha^v(\nu)$, and ordinary type
for its numerical evaluation $P_\nu$. Assume that for complex $b_\nu\ne0$,
\[
 \frac{\mathbf P_\nu}{1\otimes b_\nu}\longrightarrow P^\circ,\qquad
 \det(P^\circ(1\otimes C_*))\ne0 .
\]
The $r d_-$ evaluations $w(P_\nu a_\nu)_i$ can be expressed as fixed
$\Omega$-linear forms on $x^v$. They can replace $r d_-$ distinct coordinate
forms to give an invertible system. Each replacement from group $h$
can be assigned to a replaced column $c$ satisfying
$|u_c^v|\gg |b_\nu|s_h$, on a common subsequence.
This includes the case $d=r=1$, $a_1=C_\nu=1$, $V=A^+$.
\end{lemma}
\begin{proof}
Expand $w f_\alpha^v$ in the embedded $A^+$ over $k$, and then expand
the products with $a_j$ in the embedded $V$. Only then multiply by the
left coefficient $c_\alpha$. The resulting coefficient matrix $Q$ is
fixed over $\Omega$. Formula \eqref{eq:lift} gives an equality in
$\mathcal B^{1\times r}$,
\begin{equation}\label{eq:tensor}
 \sum_c Q_{iw,c}\otimes\bigl(u_c^v (C_\nu)_{j_c,*}\bigr)
   =(1\otimes w)\,(\mathbf P_\nu)_{i,*}(1\otimes C_\nu).
\end{equation}
For each pair $h,c$, pass to a subsequence on which either
$|b_\nu|s_h=O(|u_c^v|)$ or $|u_c^v|=o(|b_\nu|s_h)$.
Indeed, failure of the second estimate gives a fixed positive lower
bound for the ratio along some subsequence. There are only finitely
many pairs. Let $D_h$ be the set of columns in the first case.
These sets are nested increasingly since the scales decrease.

All rows through group $h$ have full row rank on $D_h$. Otherwise take
a fixed nonzero vector $(\rho_{iw})$ over $\Omega$ in their left kernel
there. Let $g\le h$ be its first active group. Multiply \eqref{eq:tensor}
by $\rho_{iw}\otimes1$, sum, and divide by $1\otimes(b_\nu s_g)$.
The allowed columns disappear exactly. For the remaining columns the
normalized terms tend to zero, since $C_\nu$ is bounded. The right side
tends to
\[
 (\gamma_i)_{i=1}^r P^\circ(1\otimes C_*),\qquad
 \gamma_i=\sum_{w\in\mathcal W_g}\rho_{iw}\otimes\ell_w .
\]
At least one $\gamma_i$ is nonzero by independence over $k$. The
displayed row would therefore be nonzero over $\mathcal L$, contradicting
the zero limit of the left side of \eqref{eq:tensor}.

As groups are added the columns already selected remain independent.
Extend them inside $D_h$ up to the current row count. Pair the newly
chosen columns bijectively with the new rows. The final minor is nonzero,
so retaining the complementary coordinate rows completes the system.
\end{proof}

\paragraph{Costs of the monomial coordinates.}
Suppose $h(y_i)\le\eta N$, with $z$ as in Definition~\ref{def:E}.
Fix degrees $L',P'$. For each sufficiently large $N$ one can choose
a positive integer $D'=D'(N)$ clearing the denominators outside $S$
of all the corresponding monomials $u$ at once, such that for every
nonzero one
\begin{equation}\label{eq:cost}
 \sum_{v\in S}d_v\log|D'u|_v
 \le C_0 L'\eta N+o(N),\qquad C_0=[K:\Q]s+1 .
\end{equation}
For $w\in K$ choose a positive integer clearing $w$ with logarithm at
most $[K:\Q]h(w)$, for example the norm of its denominator ideal.
Use the product of such integers for the $y_i$ to power $L'$ and for
the small-height $z_j$ to power $P'$. The latter cost is $o(N)$.
The $S$-unit contribution to the sum is exactly zero. The remaining
$y$ monomial has height at most $L'\eta N$. This proves
\eqref{eq:cost}. For any fixed family the projective height of the
nonzero vector of these coordinates, also after multiplying each by
an integer of size at most $e^N$, is $O(N)$ by summing affine heights.
The constant here may depend on $t,P'$ and the unit height bounds.

\section{A scalar estimate and separation}
\label{sec:sep}
\begin{lemma}\label{lem:scalar}
Fix a Galois number field $K\subset\C$, a finite set $S$ as above,
the number $s$ of first variables, a degree bound $D_1\ge0$ and
$\theta>0$. There is $\eta_0>0$ with the following property. Take
any $t$ and a fixed finite family of $c_\alpha\in\Omega$ and
polynomials $f_\alpha$ over $K$ of $y$-degree at most $D_1$.
Let $y_\nu\in K^s$ and $z_\nu\in K^t$ vary with $N=N_\nu\to\infty$.
Assume $h(y_{\nu,i})\le\eta_0 N$ eventually and impose the two
alternatives of Definition~\ref{def:E} on each sequence
$(z_{\nu,j})_\nu$ at this scale. Put $f_{\alpha,\nu}=f_\alpha(y_\nu,z_\nu)$
and $P_\nu=\sum_\alpha c_\alpha f_{\alpha,\nu}$. No choice of
$b_\nu\in\C^\times$ on a tail can give both a nonzero formal limit
and the following eventual bound.
\begin{equation}\label{eq:scalar}
 \sum_\alpha c_\alpha\otimes(f_{\alpha,\nu}/b_\nu)\longrightarrow P^\circ\ne0,
 \qquad |P_\nu|\le |b_\nu|e^{-\theta N}.
\end{equation}
The threshold $\eta_0$ is independent of the fixed number and degrees
of the $z$ variables, their height constants and the coefficients.
\end{lemma}
\begin{proof}
Adjoin all conjugates of the $y$ variables. In the proof, $s$
in $C_0$ and the first binomial ratio counts the enlarged block.
Its size is known before we choose $\eta_0$. Choose $L$ so the first binomial ratio of Lemma~\ref{lem:growth}
for increment $D_1$ is at most $\sqrt2$. Choose
$2C_0(L+D_1)\eta_0<\theta/2$. Only now introduce the $z$ variables,
adjoin their conjugates and take a common bound $U_1$ for the second
degrees. Choose $P$ to obtain the same ratio in the second group with
increment $U_1$.
Use the diagonal extraction of Section~\ref{sec:plane} and take
$A^-=A(L,P)$, $V=A^+=A(L+D_1,P+U_1)$, so $d_+\le2d_-$.
Apply Lemma~\ref{lem:pivot} with $a_1=C_\nu=1$. At each infinite
place use the inverse conjugation described after \eqref{eq:approx}.
The same numerical and formal limits are obtained. Take a common
subsequence over the finitely many places.

Each replaced row is bounded by a constant times $|u_c^v|e^{-\theta N}$.
Use the monomial basis multiplied by $D'$ as input. By \eqref{eq:cost}
if the product is nonzero, its logarithm divided by $N$ is at most
$d_+ C_0(L+D_1)\eta_0-d_-\theta+o(1)$, since the infinite weights
sum to one. This is eventually bounded above by a negative constant.
Equivalently, the product is bounded by an exponential with
a strictly negative rate, an inequality that also covers the value zero.
Lemma~\ref{lem:st} contradicts independence on every subsequence
after cancellation of the common positive integer.
\end{proof}

\begin{theorem}[Separation]\label{thm:sep}
The multiplication map $\Omega\otimes_k E\longrightarrow\C$ is injective.
Moreover $F\otimes_E\bar E\to\C$ is injective, and $F\cap\bar E=E$.
\end{theorem}
\begin{proof}
Suppose a nonzero $\sum_i c_i\otimes u_i$ evaluates to zero. The
inclusion $E\subset\C$ remains injective after tensoring with $\Omega$
over $k$, so this tensor is still nonzero in $\mathcal B$. Apply the
simultaneous approximation property to $(u_i)$ and fix its initial
data $K,S,s,D,C$ with $C>0$. Take $\eta_0$ from
Lemma~\ref{lem:scalar} with $\theta=1$ and $D_1=D$.
Choose $\sigma=\min(1,\eta_0/C)$, then $A=2$. On an infinite
subsequence the same polynomial tuple works. With
$P_\nu=\sum_i c_iG_i$ and $b_\nu=D_0$, the formal limit is
$\sum_i c_i\otimes u_i$, whereas
$|P_\nu|/|b_\nu|\le e^{-2N}\sum_i|c_i|\le e^{-N}$
eventually. This contradicts the scalar estimate.

The image of the multiplication map is $E[\Omega]$, with fraction
field $F$. Let $L$ be any extension of $E$. Base change identifies
\[
 L\otimes_E E[\Omega]\simeq \Omega\otimes_k L,\qquad
 l\otimes(e\omega)\longmapsto\omega\otimes el .
\]
The ring on the right is a domain by Section~\ref{sec:pivot}. Since
extension of scalars over $E$ preserves injections, the nonzero
elements of $E[\Omega]$ remain nonzero there. Localizing gives an
embedding
\[
 L\otimes_E F\ \hookrightarrow\ \Fr(\Omega\otimes_k L).
\]
For $L=\bar E$ the source is algebraic over $F$, hence a field. Its
unital evaluation into $\C$ is injective. Linear disjointness gives
$F\cap\bar E=E$.
\end{proof}

For $L=\C$ write $x^\sharp$ for the image of $1\otimes x$ under
this embedding. Explicitly, $F\to\mathcal L$ sends each
$\omega\in\Omega$ to $\omega\otimes1$ and $e\in E$ to $1\otimes e$.
The ordinary real or complex coordinates of planes enter through the
other factor of $\C\otimes_E F$, so $z\in\C$ in those coordinates
goes to $1\otimes z$.
\section{Two constraints on a single plane}
\label{sec:W}
Let $a_\nu\in\Z^d$ with $H=\|a_\nu\|_\infty\to\infty$,
$a_\nu/H\to a_*\ne0$. Fix the zero pattern and assume that for
nonzero coordinates the following limits exist.
\[
 t_j=\lim\frac{\log|a_{\nu,j}|}{\log H},\qquad
 \beta_j=\lim\frac{\log(a_{\nu,j})_{\out}}{\log H}.
\]
Use $t_j=\beta_j=0$ for zero coordinates. These conventions give
$0\le\beta_j\le t_j\le1$. For finitely many fixed forms $L_i$ over $F$
assume $|L_i(a_\nu)|\le H^{1-\lambda_i+o(1)}$ with finite
$\lambda_i\ge0$. Give coordinate rows $e_j$ weight $1-t_j$.

\begin{theorem}[Relative weight and rank bounds]\label{thm:W}
There is a real linear subspace $T$ of dimension $r\ge1$ containing $a_*$ on which
each identically zero coordinate vanishes. Whenever $L_i^\sharp$ for
$i\in I$ and $e_j$ for $j\in J$ restrict to a basis on $T$ over $\mathcal L$,
and $B$ is any coordinate basis on $T$, one has
\begin{equation}\tag{W}\label{eq:W}
 \sum_{i\in I}\lambda_i+\sum_{j\in J}(1-t_j)
       +\sum_{j\in B}(t_j-\beta_j)\le r .
\end{equation}
On that same plane,
\begin{equation}\tag{W+}\label{eq:Wp}
 \rk_{\mathcal L}\bigl(\{L_i^\sharp|_T:\lambda_i>0\}
             \cup\{e_j|_T:t_j<1\}\bigr)<r .
\end{equation}
\end{theorem}
\begin{proof}
Include the coordinate forms in our list. Multiply all forms by a
common nonzero denominator in $E[\Omega]$ to express their coefficients
as finite sums of products from $\Omega$ and $E$. This fixed scaling
preserves the weights and the formal ranks. In what follows $L$ denotes
selected rows after scaling. Approximate all right coefficients simultaneously with
$N=\lceil\log H\rceil$ and $A$ larger than all weights by at least two.

Take the least positive excess $\xi$ of the left side of \eqref{eq:W}
over $r$ as $1\le r\le d$ and all index sets with
$|I|+|J|=|B|=r$ vary. Ignore independence in this finite minimum.
Let $\lambda_0$ be the least positive weight, including coordinates.
Use one for an empty minimum in either definition. In particular,
with no positive weight, \eqref{eq:Wp} holds since $r\ge1$.
Choose $\delta>0$ with $d\delta<\xi/4$.
We may enlarge degree bounds to be positive. Adjoin the conjugates
of the first block before counting its size $s$ in $C_0$ and fixing
the $y$ stages of Section~\ref{sec:plane}. Set $L_{\max}=l_d$. Obtain $\eta_0$ from
Lemma~\ref{lem:scalar} at $D_1=d(D+L_{\max})$, $\theta=\lambda_0/2$.
Choose $\eta=C\sigma\le\eta_0$ so small that
\begin{equation}\label{eq:budget}
 d\big((1+\delta)(1+C_0L_{\max}\eta)-1\big)<\xi/2 .
\end{equation}
Now fix $t,U$, the remaining stages and a subsequence with one polynomial
tuple. Construct $T$ as in Section~\ref{sec:plane} before choosing any
violating basis. We use this same chart and the same low-degree
relations for \eqref{eq:Wp}.

\paragraph{Proof of \eqref{eq:W}.}
Suppose a violation exists. Assemble the $r$ chosen rows in $L$,
including the selected coordinate rows. At each infinite place form
$P_\nu$ by replacing right coefficients by the approximations, then
clearing their common denominator $D_\nu$, also on coordinate rows.
Inverse conjugation gives at each place
\[
 \mathbf P_\nu/(1\otimes D_\nu)\to L^\sharp,\qquad
 P_\nu/D_\nu=L+O(e^{-AN}).
\]
Lemma~\ref{lem:pivot} applies to the basis containing the $B$ blocks.
The error after applying to $a_\nu$ is $O(He^{-AN})$. A replaced row
of weight $\lambda$ paired with column $c$ has absolute value at most
\[
 O(s_h|D_\nu| H^{1-\lambda+o(1)})
   \ll |u_c^v| H^{1-\lambda+o(1)} .
\]
Compare with $H|u_c^v|$, even for a small integer coordinate.
Each infinite place uses the same input $D'x$ and its own fixed
invertible forms. At finite places use coordinates. Each $j\in B$
occurs in $d_+$ columns. The sum of its weighted logarithmic contributions
at primes in $S_0$ in one column is
$-(t_j-\beta_j)N+o(N)$. Other integer contributions there are nonpositive.

If the product is nonzero, its logarithm divided by $N$ is bounded above by
\[
 \ell(1+C_0L_{\max}\eta)
 -d_-\left(\sum_{i\in I}\lambda_i+\sum_{j\in J}(1-t_j)\right)
 -d_+\sum_{j\in B}(t_j-\beta_j)+o(1).
\]
By \eqref{eq:bounds}, \eqref{eq:budget} and the excess, this is at most
$-d_-\xi/2+o(1)$. The resulting exponential bound also holds when
the product is zero. Lemma~\ref{lem:st} contradicts basis independence.
The mixed basis indexed by $I,J$ controls the archimedean
evaluations. The coordinate basis $B$ determines which integer
factors we count at the chosen finite primes. The argument never
requires $J\subseteq B$.

\paragraph{Proof of \eqref{eq:Wp}.}
If the rank were full, take $r$ independent rows of positive weight.
Use the preceding $L,P_\nu,D_\nu$ at the distinguished embedding, now
with those rows. In the notation of Section~\ref{sec:plane} form
\[
 G_\nu=\det\begin{pmatrix}P_\nu\\W_0(\nu)\end{pmatrix},\qquad
 b_\nu=\varepsilon_{B_0}D_\nu^r\det W_{0,B_0^c}(\nu),
\]
where $\varepsilon_{B_0}$ is the sign of the permutation ordering the
columns as $B_0,B_0^c$. An empty minor is one. In this order write
$W_0(\nu)=[W_f\mid W_p]$. The normalized chart is the vertical
stack of $I_r$ and $-W_p^{-1}W_f$. Right-multiply the reordered matrix
by the block lower unitriangular matrix with lower left block
$-W_p^{-1}W_f$. The product is block upper triangular with diagonal
blocks $P_\nu C_\nu$ and $W_p$. Taking determinants
and using $\varepsilon_{B_0}^{-1}=\varepsilon_{B_0}$ gives
\begin{equation}\label{eq:block}
 G_\nu/b_\nu=\det((P_\nu/D_\nu)C_\nu).
\end{equation}
For the identity in $\mathcal B$ replace $P_\nu$ by $\mathbf P_\nu$,
retaining the coefficients from $\Omega$ on the left. Embed
$W_0(\nu),C_\nu,D_\nu$ entrywise by $z\mapsto1\otimes z$.
The formal limit is
$\det(L^\sharp(1\otimes C_*))\ne0$.

Numerically $M_\nu=(P_\nu/D_\nu)C_\nu$ is bounded, while
$v_\nu=(a_\nu)_{B_0}/H$ satisfies $\|v_\nu\|_\infty\ge1/r$ and
$\|M_\nu v_\nu\|_\infty\le H^{-\lambda_0+o(1)}$. Multiply by the bounded
adjugate to get $|G_\nu/b_\nu|\le e^{-\lambda_0 N/2}$ eventually.
The chosen relations are fixed polynomials in $y,z$. Thus $G_\nu$
contains no integer vector variable. Its $y$-degree is at most
$rD+(d-r)l_i\le D_1$, and its $z$-degree is fixed.
Lemma~\ref{lem:scalar} now supplies the contradiction, regardless of the
size of $b_\nu$.
\end{proof}

The conclusion concerns a limit of moving planes. Requiring the
original points to lie in finitely many fixed proper subspaces for all
coefficient systems over $F$ would already fail for $\Lambda\in E$.
With $q_j=10^{j!}$ and $p_j=q_j\sum_{i\le j}10^{-i!}$,
$0<q_j|q_j\Lambda-p_j|<2q_j^{1-j}$ and the ratios $p_j/q_j$
strictly increase. Thus each proper real subspace of $\R^2$ meets
at most one of the points, while $q_j|q_j\Lambda-p_j|<q_j^{-1}$
for all sufficiently large $j$. These approximants also rule out R
for the single coefficient $\Lambda$. Mere transcendence over $\Q$
would be insufficient.

\section{From ranks to products}
\label{sec:R}
We first record the rank conclusion for complex planes. We then
prove the real counterpart needed for Theorem~\ref{thm:R}.
\begin{lemma}\label{lem:transfer}
Under \eqref{eq:r0}, $D_X^\sharp$ restricted to any right complex
$u$-plane has rank $\min(u,n)$. Each nonempty row submatrix of $X$
also satisfies the corresponding condition. For a complex basis
matrix $C$ of the plane the restriction is represented by
$D_X^\sharp(1\otimes C)$.
\end{lemma}
\begin{proof}
First take $u=n$. Let $C$ be a complex basis matrix with $n$
columns and let $A$ be the $\bar E$-algebra generated by its entries.
Fix a nonzero $n$-row minor of $C$. The specialization argument in
Section~\ref{sec:pivot}, now over $\bar E$, gives a map
$\sigma:A\to\bar E$ preserving this minor's nonvanishing.
The formal product has its determinant in
\[
 A\otimes_E F\ \hookrightarrow\ \C\otimes_E F\
    \hookrightarrow\ \mathcal L.
\]
Indeed the matrix entries of $C$ lie in the first factor, and those
of $D_X$ in the second. Both arrows are injective by flatness over
$E$ and the localization argument in Section~\ref{sec:sep}.
If the determinant vanished formally, applying
$a\otimes f\mapsto\sigma(a)f$ would give
$\det(D_X\sigma(C))=0$, contrary to \eqref{eq:r0}.
For $u<n$, extend the basis to $n$ independent columns. For $u>n$,
retain any $n$ basis columns. These two operations give the claimed
rank in the remaining dimensions.

For a subset of $b'$ rows, take a test matrix $C'$ for the smaller
system and insert zero rows in the missing numerator positions.
Append the missing numerator axes. The columns remain independent
by restriction to the original coordinates followed by the new ones.
Ordering the rows of $X$ with the chosen subset first gives a
block lower triangular product with diagonal blocks
$D_{X_I} C'$ and $-I_{n-b'}$. Hence its nonvanishing determinant
forces $\det(D_{X_I} C')\ne0$.
\end{proof}

\paragraph{Real specialization.}
The specialization in Lemma~\ref{lem:transfer} need not preserve
reality. We use a different construction for \eqref{eq:r0real}.

\begin{lemma}\label{lem:conjugation}
Both $E$ and $\bar E$ are stable under complex conjugation.
For $z\in E$ its real and imaginary parts belong to $E_0=E\cap\R$.
\end{lemma}
\begin{proof}
Use the enlarged blocks following Definition~\ref{def:E}. Conjugate
the coefficients and use the conjugate variables. The degrees,
heights, unit conditions and absolute errors are preserved, and the
new denominator is nonzero whenever the original one is. Thus a tuple
can be approximated after conjugation. Conjugating a polynomial
equation over $E$ gives the assertion for $\bar E$. For real and
imaginary parts use $z+\bar z$ and $z-\bar z$, dividing by $2$
and $2i$ respectively, since $i\in k\subset E$.
\end{proof}

\begin{lemma}\label{lem:simple-root}
Let $x$ be a simple real root of a real polynomial $P$, and let
real polynomials $P_j$ converge to $P$ pointwise on $\R$.
There exist $x_j\to x$ with $P_j\ne0$ and $P_j(x_j)=0$ eventually.
\end{lemma}
\begin{proof}
Write $P(T)=(T-x)R(T)$ with $R(x)\ne0$. For arbitrarily small $d>0$
we have $P(x-d)P(x+d)<0$. At these two fixed points the signs
persist for large $j$. Hence $P_j$ is nonzero with a root within $d$
of $x$. Choosing a closest real root whenever $P_j$ is nonzero
and has one, and $x$ otherwise, gives the claimed sequence.
\end{proof}

A germ of sequences is a sequence modulo eventual equality, with
termwise ring operations. Write $\mathcal G(\R)$ and $\mathcal G(\C)$
for the corresponding rings and regard constants as constant germs.

\begin{lemma}\label{lem:real-specialization}
Let $K\subseteq\R$ be a subfield and $S'$ a finite set of reals.
There are a subfield $L\subseteq\R$ containing $K$ and $S'$ and
a $K$-embedding $\sigma:L\to\mathcal G(\R)$ such that each
$\sigma(z)$ is represented by a sequence of reals algebraic over $K$
converging to $z$.
\end{lemma}
\begin{proof}
Start with constants on $K$ and adjoin the elements of $S'$ one at
a time. Given such a map on $L$, let $x$ be the next element.
If $x$ is transcendental over $L$, assign it a sequence of rationals
tending to $x$. Otherwise let $P$ be its minimal polynomial over $L$.
In characteristic zero $x$ is a simple root. Replacing each coefficient
by a representative of its image gives polynomials $P_j$ converging
pointwise to $P$. By Lemma~\ref{lem:simple-root} there are real roots
$x_j$ tending to $x$ on a tail where $P_j\ne0$. These roots are
algebraic over $K$ by transitivity. Fill any missing initial terms
with zero and assign $x$ this germ.

In both cases evaluation defines a homomorphism on $L[x]$, since in
the algebraic case the minimal polynomial relation holds in the germ
ring. Sums and products preserve the required convergence and
algebraicity. Every nonzero element maps to a unit, since the
corresponding sequence has nonzero limit and is eventually nonzero.
Taking quotients therefore extends the map to $L(x)$ with the same
properties.
\end{proof}

\begin{lemma}[Real determinant test]\label{lem:real-transfer}
Condition \eqref{eq:r0real} is equivalent to
\begin{equation}\tag{FR}\label{eq:fr}
 \det(D_X^\sharp(1\otimes C))\ne0\quad
 (C\in M_{m+n,n}(\R),\ \rk C=n).
\end{equation}
Both tests pass to every nonempty row submatrix. Under this condition
the restriction of $D_X^\sharp$ to every right real $u$-plane
has rank $\min(u,n)$ over $\mathcal L$.
\end{lemma}
\begin{proof}
Suppose \eqref{eq:fr} holds. If a matrix $C$ over $K_0$ failed
\eqref{eq:r0real}, the determinant would vanish already in
$\bar E\otimes_E F$ by Theorem~\ref{thm:sep}. Its image in
$\mathcal L$ would vanish as well, contrary to \eqref{eq:fr}.

Conversely assume \eqref{eq:r0real}, and suppose a real $C$ of rank
$n$ gives zero in \eqref{eq:fr}. Apply
Lemma~\ref{lem:real-specialization} over $E_0$ to its entries.
The field $L(i)$ contains $E$ by Lemma~\ref{lem:conjugation}.
The map $\sigma$ extends to $L(i)\to\mathcal G(\C)$ by applying it
to real and imaginary parts and fixing $i$. It fixes $E$. As in
Lemma~\ref{lem:transfer}, the determinant vanishes already in
$L(i)\otimes_E F$. Applying $a\otimes f\mapsto\sigma(a)f$ with $f$
constant gives zero in $\mathcal G(\C)$.

Choose real representatives for the entries of $\sigma(C)$ as in
Lemma~\ref{lem:real-specialization}, forming matrices $C_j$.
Their entries belong to $K_0$ since they are algebraic over $E_0$.
The germ identity says $\det(D_X C_j)=0$ eventually.
A fixed nonzero $n$-row minor of $C$ maps to a unit, so the
corresponding minor of $C_j$ is eventually nonzero. This contradicts
\eqref{eq:r0real}.

For \eqref{eq:fr}, the row construction of Lemma~\ref{lem:transfer}
uses only real columns and gives the same block triangular matrix
over $\mathcal L$. Extending or selecting real columns as in that
lemma gives the rank in every dimension.
\end{proof}

\begin{lemma}\label{lem:add}
In Theorem~\ref{thm:W} select $b'$ forms $L_i$ with $\lambda_i>0$,
renumbered along with their weights from $1$ to $b'$. Let
$T^0=T\cap\bigcap_{t_j<1}\ker e_j$, of dimension $u$.
If the restrictions of these $L_i^\sharp$ to $T^0$ have rank
$\min(u,b')$ over $\mathcal L$, then
$u>b'$ and $\sum_{i=1}^{b'}\lambda_i\le\sum_{j=1}^d\beta_j$.
\end{lemma}
\begin{proof}
Choose a basis $J_0$ for the span on $T$ of the coordinates with $t_j<1$.
The joint rank is $r-u+\min(u,b')$, strictly less than $r$ by
\eqref{eq:Wp}. Hence $u>b'$. The rows and $J_0$ are independent.
Extend them by coordinates to a basis, writing $J$ for the coordinates
used, including $J_0$. Extend $J$ alone to a coordinate basis $B$.
For $j\in B\setminus J$ we have $t_j=1$, since otherwise $e_j|_T$
lies in the span of $J_0\subseteq J$, contradicting independence on $B$.
Hence $\sum_{j\in J}(1-t_j)=\sum_{j\in B}(1-t_j)$. By \eqref{eq:W},
\[
 \sum_i\lambda_i
 \le r-\sum_{j\in B}(1-t_j)-\sum_{j\in B}(t_j-\beta_j)
 =\sum_{j\in B}\beta_j\le\sum_j\beta_j .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:R}]
Suppose \eqref{eq:rpp} fails for arbitrarily large $H$.
Set $\delta=\min\{\epsilon,1\}/2$ and $\rho=\delta/n$.
For $E_i=(Xq+Yh+b-p)_i$, fix $I=\{i:|E_i|<H^{1-\rho}\}$
along a subsequence. Put $b'=|I|$. Each omitted factor $(p_i)_{\out}|E_i|$ is at least $H^{1-\rho}$.
Since $(n-b')\rho\le\delta$ and $2\delta\le\epsilon$,
\[
 \PO(q)\PO(h)\PO(p_I)\prod_{i\in I}|E_i|<H^{b'-\delta}.
\]
Thus $b'>0$, since the integer factors are at least one.
Adjoin $1$ to $h$ and the column $b$ to $Y$.
Take $a=(q,p_I,h)$ of length $d$ and put $A=\|a\|_\infty\ge H$.
Since $b'-\delta\ge0$, the bound persists with $H$ replaced by $A$.
For $H>1$ put
\[
 \alpha_j=\log((a_j)_{\out})/\log A,\qquad
 \ell_i=\min\{d+2,1-\log|E_i|/\log A\}\quad(i\in I),
\]
using $\ell_i=d+2$ if $E_i=0$. Then $0\le\alpha_j\le1$,
$\ell_i\ge\rho$ and $|E_i|\le A^{1-\ell_i}$.
If any $\ell_i=d+2$, then $\sum_j\alpha_j+\delta\le d+\delta
\le\sum_{i\in I}\ell_i$. Otherwise logarithms give
$\sum_j\alpha_j+\sum_{i\in I}(1-\ell_i)\le b'-\delta$.
Thus in both cases $\sum_j\alpha_j+\delta\le\sum_{i\in I}\ell_i$.
Pass to a common subsequence with fixed zero pattern and the limits
in Theorem~\ref{thm:W}, using $A$ as height and $\lambda_i=\lim\ell_i$.
Then $\sum_j\beta_j+\delta\le\sum_{i\in I}\lambda_i$ with
$\lambda_i\ge\rho>0$.

All coordinates of $h$ vanish on $T^0$ because their absolute values
are at most $H^{1-\tau}\le A^{1-\tau}$, so $t_j\le1-\tau<1$.
Thus the restrictions of the error rows are those of
$[X_I^\sharp\mid-I_{b'}]$ on the projection of $T^0$ to the
$(q,p_I)$ coordinates. This projection is injective on $T^0$.
Its image is a real $u$-plane, so Lemma~\ref{lem:real-transfer}
gives rank $\min(u,b')$. Lemma~\ref{lem:add} contradicts the strict
excess. Under \eqref{eq:r0}, Lemma~\ref{lem:transfer} gives the
same rank directly by extending the projected basis to complex scalars.
\end{proof}
\section{Examples and sharpness}
\label{sec:sharp}
\begin{corollary}[Remainder matrices]\label{cor:wr}
Let $x\in(F\cap\R)\setminus E$. Number the rows and columns from
zero. Let $X_{ij}(x)$ be the coefficient of $Z^i$ in the remainder
of $Z^{n+j}$ modulo $(Z-x)^n$. Theorem~\ref{thm:R} applies to
$X(x)+U$ for every $U\in M_{n,m}(E\cap\R)$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:sep}, $x$ is transcendental over $\bar E$.
The map $D_X$ takes the remainder of
$\sum_j q_j Z^{n+j}-\sum_i p_i Z^i$. Apply this correspondence to the columns of a test matrix
$C$ in \eqref{eq:r0}. The resulting polynomials $P_1,\ldots,P_n$
are independent over $\bar E$, since the powers used above form a
basis through degree $m+n-1$. The columns of $D_X C$ are the
coefficient vectors of the remainders. Passing from powers of $Z$
to powers of $Z-x$ is upper triangular with diagonal entries one.
The Taylor coefficients of orders $0$ through $n-1$ are unchanged
by taking the remainder. Hence
\[
 \det(D_X C)=
 \det\bigl(P_j^{(i)}(x)/i!\bigr)_{0\le i<n,\,1\le j\le n}.
\]
We first show that the determinant with $x$ replaced by an
indeterminate is a nonzero polynomial. Otherwise there is a nonzero vector of polynomial
coefficients $a_j$ such that
$\sum_j a_jP_j^{(i)}=0$ for $0\le i<n$. We argue by induction on
the number of columns. Fix $j$ with $a_j\ne0$. Differentiation and
subtraction of the next relation show that $(a'_l)_l$ is also a
relation for the first $n-1$ rows. Therefore
$(a_ja'_l-a'_ja_l)_l$ is such a relation with zero $j$-th component.
Induction on the remaining independent polynomials makes it zero.
Since $a_j\ne0$, the derivative vector is then a relation for all
$n$ rows. Repeated differentiation up to the largest coefficient
degree yields a nonzero constant relation in characteristic zero,
a contradiction. The empty set initializes the induction. Evaluation
at $x$ preserves nonvanishing by transcendence. The shift $U$ is
absorbed by the invertible change $p\mapsto p-Uq$ over $\bar E$.
\end{proof}

For $\Lambda$, fix $\sigma,A$ and, for sufficiently large $N$, take
$j$ maximal with $j!\le\sigma N$. Put
$y=\sum_{i=1}^j10^{-i!}$. Its denominator divides $10^{j!}$ and
$0<y<1$, so $h(y)\le(\log 10)\sigma N$. Since $j\to\infty$,
\[
 (j+2)!>(j+2)\sigma N>(A+2)N
\]
eventually. If $(j+1)!\le(A+2)N$, take $z=10^{-(j+1)!}$ and use
$y+z$. Otherwise take $z=1$ and use $y$. In both cases $z$ is a
$\{2,5\}$-unit of height at most $(A+2)N\log 10$, and the
omitted tail is at most $2\cdot10^{-(A+2)N}\le e^{-AN}$ on a tail.
This proves $\Lambda\in E$ with one variable of each kind and both
degree bounds equal to one.

Since $\exp(\pi i)=-1$, the logarithm membership result of \cite{CP}
places $\pi i$ in $\PP$. Divide by $i\in k^\times$. The transcendence
of $\pi$ and Theorem~\ref{thm:sep} give $\pi\notin E$ for $\Omega=\PP$.
Thus $\pi+\Lambda\in F\setminus E$. Taking $n=m=2$ and expanding
the two remainders gives \eqref{eq:explicit}.

\begin{corollary}\label{cor:power}
For real $x\in F\setminus E$ and every $d\ge1$ we have $w_d(x)=d$.
Here $w_d(x)$ is the supremum of those real $w$ for which
$0<|P(x)|\le\HT(P)^{-w}$ holds for $P\in\Z[Z]$ of degree at most $d$
and arbitrarily large height $\HT(P)$, the largest absolute value
of a coefficient, including the constant term.
\end{corollary}
\begin{proof}
Take one row $(x,\ldots,x^d)$, satisfying \eqref{eq:r0} by transcendence
over $\bar E$, and $S_0$ empty. For $|\sum q_j x^j-p|\le1$ the
absolute constant coefficient is $O_x(1+\|q\|_\infty)$ with $d$ fixed.
Theorem~\ref{thm:R} gives the lower bound $\HT(P)^{-d-\epsilon}$
for large coefficient height, absorbing constants with half the
exponent margin. Constant polynomials are immediate.
Pigeonholing the fractional parts of $\sum q_jx^j$ for
$0\le q_j\le Q$ yields a nonzero difference with error at most
$Q^{-d}$ and height $O_{x,d}(Q)$. No such difference is an exact
zero, so heights are unbounded. This proves the reverse bound for the
supremum defining $w_d$.
\end{proof}

\begin{example}[A matrix that passes only the real test]\label{ex:realplane}
Let $x\in(F\cap\R)\setminus E$. Theorem~\ref{thm:R} applies to
\[
 X=\begin{pmatrix}x&-x^2\\x^2&x\end{pmatrix},
\]
including $x=\pi+\Lambda$ for $\Omega=\PP$, although
\eqref{eq:r0} fails. This one-parameter family is suggested by the
two-parameter example of Das and Simmons
\cite[\S4.1, footnote~7]{DS}.
\end{example}
\begin{proof}
For $u=(1,-i)^{\mathsf T}$, the two columns $(u,0)$ and $(0,u)$
are independent over $k$. Their images under $D_X$ are
$(x+ix^2)u$ and $-u$, giving the complex obstruction.

For the real test put $t=x^\sharp$. This element is transcendental
over the right copy of $\C$ in $\mathcal L$. Indeed, the powers of
$x$ are independent over $E$ by Theorem~\ref{thm:sep}. They stay
independent on extending scalars to $\C$ in $\C\otimes_E F$, which
embeds in $\mathcal L$.

For a real $4$ by $2$ matrix $C$ write $p_{ij}$ for the determinant
of rows $i,j$, numbered from one. Identifying reals with their right
images, we obtain
\[
 \det(D_X^\sharp(1\otimes C))=
 p_{34}+(p_{23}-p_{14})t+(p_{12}+p_{13}+p_{24})t^2+p_{12}t^4 .
\]
Vanishing would give $p_{12}=p_{34}=0$, $p_{23}=p_{14}$ and
$p_{24}=-p_{13}$. The Pl\"ucker relation
$p_{12}p_{34}-p_{13}p_{24}+p_{14}p_{23}=0$ then reads
$p_{13}^2+p_{14}^2=0$. Over $\R$ this forces every minor of order
two to vanish. Thus \eqref{eq:fr} holds, and
Lemma~\ref{lem:real-transfer} gives \eqref{eq:r0real}.
\end{proof}

\paragraph{Optimal powers.}\label{par:optimal}
We give two direct constructions before treating all the powers
together. Start with $X$ satisfying the stronger \eqref{eq:r0}.
Set $S_0=\varnothing$, $b=0$ and $k_0=0$. For each positive
integer $L$ put $Q=L^n$. Partition the unit cube into $L^{mn}$ boxes
by dividing each axis into $L^m$ equal intervals. Among the $(Q+1)^m$
vectors of fractional parts of $Xq$ with $0\le q_j\le Q$, two fall
in the same box. Taking differences gives a pair $q,p$ with
$q\ne0$, $H=\|q\|_\infty\le Q$ and
\[
 0<|X_iq-p_i|< L^{-m}\le H^{-m/n}\quad(1\le i\le n).
\]
Here Lemma~\ref{lem:transfer} applied to a single row excludes exact
equality. Fix one such pair for each $L$. Along this sequence
$H\to\infty$, since a bounded subsequence of heights would leave
only finitely many pairs and their errors could not approach zero.

Write $P=\PO(q)\PO(p)$ and $V=\prod_i|X_iq-p_i|$. We have
$H^m V\le1$. By a factor of $P$ we mean one of the $m+n$
coordinate factors. Each is at most $C_X H$ with
$C_X\ge1$, since all errors are at most one. Thus $PV\ll_X H^n$.
For each $\delta>0$, applying \eqref{eq:rpp} with $\epsilon=\delta/2$
gives, for all sufficiently large $L$,
\[
 P\ge H^{m+n-\delta/2},\qquad
 f\ge \frac{H^{1-\delta/2}}{C_X^{m+n}}
   \ge H^{1-\delta}
\]
for every factor $f$ of $P$. Each $f$ is at least one. Replacing $f$ by $H$ multiplies
$PV$ by $H/f$, so $(H/f)PV\le C_X^{m+n}H^n$. Combine this with
$PV\ge H^{n-\delta/2}$ and increase the threshold to absorb the constant.
In particular each factor is $H^{1+o(1)}$ on this same sequence.
For any $\eta>0$ and $c<1$, eventually
\[
 PV<H^{n+\eta},\qquad
 f^{c-1}PV<H^{n-(1-c)/4}\quad\text{for every factor }f .
\]
Indeed use $f\ge H^{1/2}$ and absorb the fixed constant. The threshold
may depend on the exponents. The pairs were chosen before all of them.
This proves sharpness of the powers. We do not address a constant
lower bound after division by $H^n$.

\paragraph{The auxiliary factor.}\label{par:auxiliary}
To test the power of $\PO(h)$ in the general bound,
take $n=m=k_0=1$, $\tau=1/3$, $b=0$ and $S_0=\varnothing$.
Let $x$ be as in Corollary~\ref{cor:wr} and use $X=(x)$, $Y=(x^2)$.
For each positive integer $L$, pigeonhole the fractional parts of
$xq+x^2h$ for $0\le q\le L^3$, $0\le h\le L$ into $L^4$ intervals.
Choose one difference $(q,h)\ne(0,0)$ and an integer $p$ with
\[
 |q|\le L^3,\quad |h|\le L,\quad |xq+x^2h-p|\le L^{-4}.
\]
Again $M=\max(|q|,|h|)\to\infty$ by transcendence of $x$.
Apply R+ to the two-column row $(x,x^2)$ with $\epsilon=1/4$.
Since $|p|\ll_x M$, we have $M^{3/4}\ll_x M^3L^{-4}$ and hence
$M\gg_x L^{16/9}$. Eventually $L\le M^{2/3}<M$, so
$M=H=|q|$ and $|h|\le H^{2/3}$. For each $0\le c<1$, replacing
the factor $\max(1,|h|)$ by its $c$-th power gives a product of size
\[
 O_x(H^2L^{-4+c})=O_x(H^{1-(1-c)/3})
\]
using $H\le L^3$. Thus for each $0<\epsilon<(1-c)/3$ this same
sequence eventually violates the modified bound. Allowing $\tau=0$
without restricting $Y$ would permit $Y=-X,h=q,p=b=0$.
At the other endpoint $\tau=1$, each $|h_j|\le1$, so every
auxiliary coordinate factor is one.

\paragraph{Simultaneous sharpness.}
We now prescribe the sizes of the individual errors. To construct
sharp examples we impose a hypothesis on the enlarged matrix
$A=[X\mid Y]$, with $m$ main and $k_0$ auxiliary columns.
The lower bound in Theorem~\ref{thm:R} itself tests only $X$.

\begin{theorem}\label{thm:simultaneous}
Let $m,n\ge1$, $k_0\ge0$ and let $A$ be a real $n$ by $m+k_0$
matrix satisfying the homogeneous all-numerator bound R+.
Thus for each $S_0$ and $\epsilon>0$,
\begin{equation}\label{eq:homogeneous}
 \PO(u)\PO(p)\prod_i |(Au-p)_i|\ge M^{n-\epsilon},
 \qquad M=\|u\|_\infty,
\end{equation}
for all integer $u$ of sufficiently large height $M$ and all
integer $p$. Fix $0<\alpha_j<1$ and $v_i\ge0$ with
$\sum_i v_i=m+\sum_j\alpha_j$. There is a sequence of integer
triples $(q,h,p)$ with $H=\|q\|_\infty>1$ tending to infinity,
$|h_j|\le H^{\alpha_j}$ and all errors nonzero, such that for
every fixed finite set $S_0$ of primes
\begin{equation}\label{eq:optimal}
 \begin{aligned}
 (q_l)_{\out}&=H^{1+o(1)},&
 (h_j)_{\out}&=H^{\alpha_j+o(1)},\\
 (p_i)_{\out}&=H^{1+o(1)},&
 |(Xq+Yh-p)_i|&=H^{-v_i+o(1)} .
 \end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
Put $d=m+k_0$. For $t>0$ let $0\le a_l\le1$ and $w_i\ge0$ satisfy
$\sum_l a_l=\sum_i w_i$. We first find integers $u\ne0,p$ with
\begin{equation}\label{eq:weighted-box}
 |u_l|\le e^{a_l t},\qquad |(Au-p)_i|\le 2e^{-w_i t}.
\end{equation}
Indeed there are more than $\exp(t\sum_l a_l)$ integer vectors
$z$ with $0\le z_l\le\lfloor e^{a_l t}\rfloor$. Partition the
unit cube of fractional parts of $Az$ into $\lfloor e^{w_i t}\rfloor$
equal intervals along each axis $i$. There are at most
$\exp(t\sum_i w_i)$ boxes. Two vectors land in the same box.
Take their difference and the difference of the integer parts.
The bound follows from $\lfloor s\rfloor\ge s/2$ for $s\ge1$.

Here is the uniform estimate that lets the weights vary with $t$.
For each fixed $S_0$ consider the list of $d+2n$ factors and the
matching list of exponents
\[
 (f_b)_b=\big((u_l)_{\out},\ (p_i)_{\out}/M,\ |(Au-p)_i|\big),
 \qquad
 (z_b)_b=(a_l,\ 0,\ -w_i).
\]
Each list is formed by concatenating three blocks. The exponents
sum to zero. For every $\epsilon>0$, \eqref{eq:homogeneous} gives
$\prod_b f_b\ge M^{-\epsilon}$ for large $M$. To remove this
threshold, fix a positive integer $k'$ above it and apply the bound
to $(k'u,k'p)$. Since $(k'z)_{\out}\le k' z_{\out}$ even at zero,
each new factor is at most $k'$ times the old one. Thus for
$1\le M\le e^t$,
\[
 \prod_b f_b\ge (k')^{-d-2n-\epsilon} e^{-\epsilon t}.
\]
In particular all factors are positive. By \eqref{eq:weighted-box}
we have $f_b\le C e^{z_b t}$ with
$C=2+\sum_{i,l}|A_{il}|$, using $|(Au-p)_i|\le2$ for the
numerator bound. The nonnegative differences
$\log C+z_b t-\log f_b$ sum to at most
\[
 (d+2n)\log C+(d+2n+\epsilon)\log k'+\epsilon t.
\]
This bounds each difference separately. For fixed $S_0,\epsilon$,
neither $C$ nor $k'$ depends on the weights or the pair in
\eqref{eq:weighted-box}. Dividing by $t$ and taking $\epsilon$
arbitrarily small gives $\log f_b/t=z_b+o(1)$ uniformly over these choices.

For $r=0,1,\ldots$ put $\delta=1/(r+2)$ and use
\[
 a_l=1 \quad(l\le m),\qquad
 a_{m+j}=(1-\delta)\alpha_j,\qquad
 w_i=(1-\delta)v_i+\delta m/n .
\]
The two sums agree. Take $t\ge r+2$ so large that the uniform
estimate with $S_0=\varnothing$ has error at most $\delta$.
Choose one pair in \eqref{eq:weighted-box} and write $u=(q,h)$.
For the first main coordinate the estimate gives
$\max(1,|q_1|)\ge e^{(1-\delta)t}>1$. Hence
\[
 e^{(1-\delta)t}\le H\le e^t,\qquad
 |h_j|\le e^{(1-\delta)\alpha_j t}\le H^{\alpha_j}.
\]
It follows that $M=H$ and $\log H/t\to1$. Now apply the uniform
estimate for any fixed $S_0$ to these very pairs. Letting $r\to\infty$
and restoring $M$ in the numerator factors gives \eqref{eq:optimal}.
\end{proof}

\begin{lemma}\label{lem:columns}
Both \eqref{eq:r0} and \eqref{eq:fr} pass to a selection of columns
of $X$ without repetition.
\end{lemma}
\begin{proof}
Embed a test matrix by inserting zero rows for the unselected input
coordinates and retaining all numerator rows. Projection recovers
the original columns, so independence persists. The product with
the full error matrix is unchanged in either test.
\end{proof}

\begin{corollary}\label{cor:simultaneous}
Suppose $A=[X\mid Y]$ over $F\cap\R$ satisfies \eqref{eq:r0real}.
Then Theorem~\ref{thm:R} applies to $X$, and
Theorem~\ref{thm:simultaneous} applies to $A$. In particular one may
take the $m+k_0$ columns of any shifted remainder matrix in
Corollary~\ref{cor:wr}, including the unshifted matrix at $\pi+\Lambda$
for $\Omega=\PP$.

For any $0<\tau<1$ put $\alpha_j=1-\tau$ and take $b=0$.
The power $n$ on the right of \eqref{eq:rpp} is optimal, and the
power of each integer coordinate factor on the left is optimal,
all along a single sequence for any prescribed admissible $v_i$.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:real-transfer} and Lemma~\ref{lem:columns} give the
test for $X$. Applying Theorem~\ref{thm:R} to $A$ with no further
parameters and zero shift gives \eqref{eq:homogeneous}. The remainder
matrices even satisfy \eqref{eq:r0} by the proof of
Corollary~\ref{cor:wr}.

For any allowed $\alpha_j,v_i$, the exponents in \eqref{eq:optimal}
give a full product of size $H^{n+o(1)}$, eventually below
$H^{n+\eta}$ for every $\eta>0$. Replacing one integer coordinate
factor by its $c$-th power, $c<1$, gives
$H^{n-(1-c)\gamma+o(1)}$, where $\gamma=1$ for $q,p$ and
$\gamma=\alpha_j$ for $h_j$. This is eventually below
$H^{n-\epsilon}$ for every $0<\epsilon<(1-c)\gamma$.
The sequence precedes the choices of $S_0$, coordinate, $c$ and
exponent margins. Taking all $\alpha_j=1-\tau$ gives exactly the
auxiliary constraints in \eqref{eq:rpp}. For instance, take all
$v_i=(m+k_0(1-\tau))/n$.
\end{proof}

\section{What each hypothesis contributes}
\label{sec:boundary}
\paragraph{An independent route to R.}
Under \eqref{eq:r0}, the homogeneous nearest-integer assertion R
already follows from \eqref{eq:W} without using \eqref{eq:Wp}. On a sequence of violations, take nearest integers
$p$ and use $a=(q,p)$ with $\widehat H=\|a\|_\infty\asymp H$.
Extract error exponents
$e_i=\lim\min(m+n+1,-\log |X_iq-p_i|/\log\widehat H)$, capping
zero errors as before. Fix the violating exponent $\epsilon>0$ and
put $\delta=\min(\epsilon,1)/2$. Eventually $\widehat H\le H^2$,
so $H^{-\epsilon}\le\widehat H^{-\delta}$. Apply the truncation
argument of Section~\ref{sec:R} with only the denominator factors
and with row weights $1+e_i$. It gives
$\sum_{j\le m}\beta_j+\delta\le\sum_i e_i$.
If $r\le n$, a row with $e_i>0$ is nonzero
on $T$ by the one-row case of Lemma~\ref{lem:transfer}, since the
$q$ part of $a_*$ is nonzero. Extend it to $r$ independent error rows.
Their weights alone contradict \eqref{eq:W}.
If $r>n$, all $n$ error rows are independent on $T$ by
Lemma~\ref{lem:transfer}. Together the error rows and the
$q$-coordinate rows span the dual of $T$ over $\mathcal L$,
since each $p_i$-coordinate row is a linear combination of the
$q$-coordinate rows and the $i$th error row. Extend the error rows to a
basis by $r-n$ of the $q$ coordinates, indexed by $J$. The real
coordinate rows indexed by $J$ are independent, so extend $J$ to
a coordinate basis $B$. The left side of \eqref{eq:W}
is at least $n+\sum_i e_i+\sum_{j\in J}(1-\beta_j)>r$.

\paragraph{The field of shifts.}\label{par:shifts}
For an irrational real $x$ as in Corollary~\ref{cor:wr},
the conclusion cannot hold for every real shift. Start with $q_1=2$
and $p_1=0$. Choose integers $r_j>0,m_j$ with
$|r_jx-m_j|<2^{-j}q_j^{-j}$ by elementary approximation.
Set $q_{j+1}=q_j+r_j$ and $p_{j+1}=p_j+m_j$.
Then $q_jx-p_j$ converges to a real $c$ with
$|q_jx-p_j-c|\le 2^{1-j}q_j^{-j}$ by summing the bounds on the
increments. Since $p_j=O(q_j)$,
the product $\max(1,|q_j|)\max(1,|p_j|)|xq_j-c-p_j|$ is eventually
below one. Taking $\epsilon=1$ in R+ shows that $b=-c$ lies outside
$F$. Thus even with no primes removed the restriction on shifts matters.

\paragraph{Explicit uniform family.}
For $x=\pi+\Lambda$ the entries in Corollary~\ref{cor:wr} are
\[
 X_{ij}=\sum_{l=i}^{n-1}\binom{n+j}{l}\binom{l}{i}
                  (-1)^{l-i}x^{n+j-i}.
\]
This follows by expanding the Taylor polynomial of $Z^{n+j}$ at $x$
through order $n-1$. In particular \eqref{eq:rpp} holds with $Y,b$
given by arbitrary fixed rational polynomials in $x$, uniformly over
the indicated integer variables. All entries are explicit in $x$.
The curve-period theorem in \cite{CP} supplies $\mathrm{ST}(\PP)$
for this specialization. The height threshold may depend on the chosen
polynomials.

\paragraph{Formalization.}
The \href{https://github.com/ixixi/relative-subspace-approximation}
{accompanying repository} contains the Lean sources, a correspondence
between statements and declarations, and the inputs used from
\cite{CP}. The theorem for a general field $\Omega$ assumes
$\mathrm{ST}(\Omega)$. The separate specialization to $\PP$ provides
that input and is the one used for \eqref{eq:explicit}.
The independent comparison statement in the repository covers
the explicit uniform family above. The file \texttt{checks/claims.tsv}
maps the general theorems, intermediate steps and sharpness examples
to their Lean declarations.

\paragraph{Research and preparation.}
Yuri Odagiri supplied the source material and commissioned the
development, formalization and review. OpenAI Codex agents using GPT-6
developed proofs from that material, implemented and checked the Lean
formalization and adapted the upstream library to Lean 4.35.0. Codex
agents also reviewed the mathematical arguments and their correspondence
with the Lean proofs, revised the manuscript and proofread the English.


\begin{thebibliography}{99}
\bibitem{BKM} V. Beresnevich, D. Kleinbock and G. Margulis,
\href{https://arxiv.org/abs/1302.6560v2}{Non-planarity and metric
Diophantine approximation for systems of linear forms},
arXiv:1302.6560v2.
\bibitem{BdS} E. Breuillard and N. de Saxc\'e,
\href{https://arxiv.org/abs/2101.04055v2}{A subspace theorem for manifolds},
arXiv:2101.04055v2.
\bibitem{Darling} M. Darling,
\href{https://hexagonmath.org/pdf/2612.02173v1}{From curve periods to
two-sided finite-prime digit bounds}, Hexagon 2612.02173v1.
\bibitem{DS} T. Das and D. Simmons,
\href{https://arxiv.org/abs/1510.09195v3}{A proof of the matrix
version of Baker's conjecture in Diophantine approximation},
arXiv:1510.09195v3.
\bibitem{EF} J.-H. Evertse and R. G. Ferretti,
\href{https://arxiv.org/abs/1008.2340v1}{A further improvement of the
quantitative Subspace Theorem}, arXiv:1008.2340v1.
\bibitem{GW} N. Grieve and J. T.-Y. Wang,
\href{https://arxiv.org/abs/1902.09109v2}{Greatest common divisors
with moving targets and consequences for linear recurrence sequences},
arXiv:1902.09109v2.
\bibitem{Krisman} S. Krisman,
\href{https://hexagonmath.org/pdf/2612.01588v1}{Lacunary series are
transcendental over the field of curve periods}, Hexagon 2612.01588v1.
\bibitem{Long} C. D. Long,
\href{https://hexagonmath.org/pdf/2612.05973v1}{Linear disjointness of
$E$-values and Mahler values}, Hexagon 2612.05973v1.
\bibitem{LongClass} C. D. Long,
\href{https://hexagonmath.org/pdf/2612.06250v1}{Mahler's classification
in the algebraic closure of the field of $E$-values and Mahler values},
Hexagon 2612.06250v1.
\bibitem{CP} OpenAI, \linkup{CurvePeriods/PolynomialApproximation.lean}
{Projective subspace theorem for curve periods}, Lean source at
revision \texttt{0364b3e06d1c}. The declaration is
\texttt{curve\_period\_subspace\_theorem}. See also
\linkup{Curves/PeriodDefs.lean}{the field definition} and
\linkup{Curves/PeriodBasic.lean}{membership of logarithms and $\pi$}.
\bibitem{Stacks} The Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/00FV}{Hilbert Nullstellensatz},
Tag 00FV.
\bibitem{Low} twinheterodox,
\href{https://hexagonmath.org/pdf/2612.06146v1}{Curve periods and
low-complexity digit expansions}, Hexagon 2612.06146v1.
\end{thebibliography}
\end{document}